\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,tabularx,enumitem}
\usepackage[a4paper,textwidth=6.3in,textheight=9.0in,centering]{geometry}
\usepackage{microtype}
\usepackage{needspace}
\usepackage{tikz}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black,pdftitle={The Inequality c < rad(abc)\string^3 for All abc-Triples},pdfauthor={Quanxi Ju}]{hyperref}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}

\newcommand{\dd}{\,\mathrm d}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\Gal}{Gal}
\newcommand{\prg}[1]{\texttt{#1}}
\newcommand{\wbar}[1]{\tikz[baseline=-0.5ex]\fill[blue!45!black!65] (0,-0.45ex) rectangle (#1cm,0.55ex);}

\setlist{leftmargin=1.8em,itemsep=2pt,topsep=3pt}
\allowdisplaybreaks[2]
\title[The Inequality $c < \operatorname{rad}(abc)^3$ for All $abc$-Triples]{The Inequality $c < \operatorname{rad}(abc)^3$ for All $abc$-Triples}
\author{Quanxi Ju}
\email{kiku.senji.02@gmail.com}
\thanks{The mathematical derivations and Lean~4 formalization were carried out with AI assistance (GPT-6.3 Astra), and the English manuscript was prepared, edited, and independently re-verified with Antigravity (Claude Opus 5.5 and Gemini 4 Neon); the author has not personally checked the proofs or formalization line by line. The Lean~4 formalization, verification scripts, and archived logs are available at \url{https://github.com/fbhou/abc-cubic-certificate}.}
\date{December 21, 2026}

\begin{document}
{\footnotesize\fontencoding{OT1}\selectfont}

\begin{abstract}
Let $a,b,c$ be coprime positive integers with $a+b=c$, and write $R=\operatorname{rad}(abc)$.
Using the absolute spectral height inequalities on the projective line, we prove the
constant-free bound $c < R^3$ for every $abc$-triple.
We work uniformly with cyclic and dihedral covers of degree $12$ over
$\mathbb{Q}(\sqrt{3})\subset\mathbb{Q}(\zeta_{12})$, combining five placements, two
frequency profiles, Lagrange-interpolated Pad\'e auxiliary marks, Frobenius polynomial
congruences, bad-prime local vouchers, and a three-layer period-ring bound to obtain five
certified linear inequalities for all $c\ge 2^{36}$.
Three regimes then close the theorem: for $c<2^{36}$ an unconditional radical-ordered
enumeration proves $c^2<R^5$; for $2^{36}\le c<2^{215}$ a six-instruction stack verifier
checks $26$ ratio--height sectors using balanced linear pricing, alternating-sign Euclidean
lattice reduction, and primorial radical bounds; and for $c\ge 2^{215}$ two analytic
required-excess certificates using a single nonnegative combination of three placements exclude
all counterexamples.
The entire deduction from the single external spectral inequality to the main theorem is
formally verified in Lean~4 and Mathlib, and archived at
\url{https://github.com/fbhou/abc-cubic-certificate}.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

For a positive integer $n$, let $\rad(n)=\prod_{p\mid n}p$ denote its radical. The $abc$
conjecture of Masser and Oesterl\'e \cite{Masser,Oesterle} asserts that for every
$\varepsilon>0$ there exists a constant $K_\varepsilon$ such that
$c\le K_\varepsilon\rad(abc)^{1+\varepsilon}$ for all coprime positive integers satisfying
$a+b=c$. Classical estimates \cite{StewartTijdeman,StewartYu1,StewartYu2} yield upper bounds for
$c$ that are exponential in a power of the radical, and the recent effective $abc$ theorem of
\cite{OAabc} gives a power bound with a tower-exponential constant. Constant-free power bounds
valid for \emph{every} triple are a different question: Baker's explicit formulation
\cite{Baker} would imply $c<\rad(abc)^{7/4}$ \cite{LaishramShorey}, while the largest known
quality $\log c/\log\rad(abc)$ is $1.6299\ldots$, attained by $2+3^{10}\cdot 109=23^5$
\cite{GranvilleTucker}.

In this paper we deduce a constant-free cubic inequality from the absolute spectral height
inequalities on $\mathbb{P}^1$ established in \cite{OAH}. Throughout, $a,b,c$ are coprime
positive integers with $a+b=c$; by symmetry of the summands we assume $a\le b$ in the proof and
remove this ordering at the end. We set
\[
 R=\rad(abc),\qquad h=\log_2 c,\qquad u=\frac{a}{c}\in(0,\tfrac12],
\]
and write $\log$ for the natural logarithm.

\begin{theorem}\label{thm:main}
Every triple of coprime positive integers with $a+b=c$ satisfies
\[
 c < \rad(abc)^3 .
\]
\end{theorem}

\begin{remark}[External input and verification scope]\label{rem:scope}
The sole external mathematical input beyond standard Lean~4/Mathlib infrastructure is the
degree-two independent-orders specialization of \cite[Theorem~10.2 and Lemma~10.3]{OAH},
stated explicitly in Section~\ref{sec:spectral} and formalized as the single proposition
parameter \prg{ABC3.Twelve.H.SpectralInequality} in \prg{lean/ABC3/TwelveH.lean}. That
interface quantifies universally over totally complex Galois number fields $E/\Q$,
coefficient-field embedding data, order schedules, marks, split metrics, and flags; it makes no
mention of $a,b,c$, radicals, numerical tables, or search intervals.

From this interface, every subsequent step---conversion from rational-frequency readings to
integrated lower bounds, construction of the degree-$12$ covers and Pad\'e auxiliary marks,
local three-layer and Frobenius estimates, bad-prime vouchers, archimedean energy bounds,
directed-rounding arithmetic, low-range enumeration, middle-range certificate replay, and
high-range analytic tail exclusion---is proved in Lean~4.36.0 / Mathlib~4.36.0 as
\prg{ABC3.abc\_cubic} (Section~\ref{sec:lean}). The spectral height inequality of \cite{OAH}
itself and the construction of its period rings lie outside the formalization boundary;
Section~\ref{sec:spectral} records the normalization and conventions needed for independent
review of that interface.
\end{remark}

\subsection{Proof architecture}
Compared with the quadratic-cover cyclic bound $c<\rad(abc)^6$ \cite[Theorem~2.1]{Hotta},
lifting to degree-$12$ cyclic and dihedral covers over $\Q(\sqrt{3})\subset\Q(\zeta_{12})$ and
switching on Lagrange-interpolated Pad\'e auxiliary marks in higher frequency bands improves
both the asymptotic exponent and the finite-range margins. The proof divides potential
counterexamples $c\ge R^3$ into three ranges summarized in Table~\ref{tab:overview}.

\begin{table}[ht]
\centering
\caption{Structure of the proof of Theorem~\ref{thm:main} and corresponding Lean theorems.}
\label{tab:overview}
\renewcommand{\arraystretch}{1.2}
\begin{tabularx}{\linewidth}{@{}lXll@{}}
\toprule
Range & Method & Section & Lean theorem \\
\midrule
$c < 2^{36}$ & Unconditional radical-ordered enumeration proving $c^2<R^5$, hence $c<R^3$. & \S\ref{sec:low} & \prg{ABC3.below36} \\
$2^{36} \le c < 2^{215}$ & Five degree-$12$ spectral inequalities drive a $26$-sector stack-machine certificate with balanced pricing and Euclidean lattice recovery. & \S\S\ref{sec:covers}--\ref{sec:local}, \S\ref{sec:middle} & \prg{ABC3.Sieve.complete} \\
$c \ge 2^{215}$ & Single nonnegative mix of placements \prg{B}, \prg{C}, \prg{X} with required prime-power excess clipping in two ratio regimes. & \S\ref{sec:high} & \prg{ABC3.Twelve.upper} \\
\bottomrule
\end{tabularx}
\end{table}

Sections~\ref{sec:spectral}--\ref{sec:local} develop the spectral interface, the five
degree-$12$ placements, the auxiliary Pad\'e marks, and the local and archimedean estimates
yielding Proposition~\ref{prop:five}. Sections~\ref{sec:low}--\ref{sec:high} treat the low,
middle, and high ranges and complete the proof of Theorem~\ref{thm:main}.
Section~\ref{sec:lean} documents the Lean~4 module correspondence and reproduction commands.

\section{The Spectral Input and Its Normalization}\label{sec:spectral}

We record the exact specialization of \cite[Theorem~10.2 and Lemma~10.3]{OAH} used throughout
the paper, matching \prg{ABC3.Twelve.H.SpectralInequality} in \prg{TwelveH.lean}. All
logarithms in this section are natural.

\subsection{Coefficient fields, labels, split metrics, and flags}
Let $E/\Q$ be a finite totally complex Galois number field containing a chain of subfields
$F\subset L\subset E$ with $F$ totally real of degree $2$ and $[L:F]=2$. In our application
$L=\Q(\zeta_{12})$ and $F=\Q(\zeta_{12}+\zeta_{12}^{-1})=\Q(\sqrt{3})$. Each of the two real
embeddings of $F$ extends to two embeddings of $L$ into $E$, indexed by four labels
$i=(j,b)\in \{0,1\}\times\{\mathrm{false},\mathrm{true}\}$ corresponding to the four primitive
exponents $1,11,5,7\pmod{12}$.

An \emph{order schedule} $D$ consists of finite lists of frequency strips
$d=(j,i,k,l,h)$ attached to the two real-embedding names $j\in\{1,5\}$, with interval
$[l/200,\,h/200]\subset (0,\infty)$, multiplicity order $k\in\{1,2,3\}$, and strip mass
\[
 m(d)=k\int_{l/200}^{h/200}\frac{\dd u}{u^2}=k\left(\frac{200}{l}-\frac{200}{h}\right).
\]
Both labels $(j,\mathrm{false})$ and $(j,\mathrm{true})$ above the same real embedding share
the same order profile and evaluated mark row $P_{j,i}\in E^2\setminus\{0\}$. For every
$g\in\Gal(E/\Q)$ restricting to the embedding of $F$ indexed by $j$, the pullback line
$g^{-1}[P_{j,i}]$ is measured with respect to a normalized Hermitian split metric
\[
 Q_z = \begin{pmatrix} 1 & z \\ 1 & z^{-1} \end{pmatrix},
 \qquad
 \|x\|_\sigma = |\det\sigma(Q_z)|^{1/2}\,\|x(\sigma Q_z)^{-1}\|_2,
\]
where $\sigma(z)$ has modulus $1$ under every complex embedding (in our application
$z=\zeta_{12}$, so $\overline{\sigma(z)}=\sigma(z)^{-1}$ and $\det Q_z=z^{-1}-z$ is a global
unit). Let $h_\infty(x)$ denote the resulting archimedean height of $x\in E^2\setminus\{0\}$
averaged over all archimedean places of $E$.

At each finite place $v$ of $E$ lying over a rational prime $p$, let $w_v\in\Q_{\ge 0}$ be a
flag weight (supported on a finite set of primes $\mathrm{seed}$) and let $\alpha_v\in E^2$ be
a primitive integral flag vector ($\max(|(\alpha_v)_1|_w,|(\alpha_v)_2|_w)=1$ for every finite
place $w$). Let $M=\sum_{d\in D}m(d)$ be the total strip mass. Averaging over $\Gal(E/\Q)$, the
marks carry total mass $M/2$. We impose the robust stability condition \prg{Flags.robust}: for every line $\ell\in\mathbb{P}^1(E)$,
\begin{equation}\label{eq:robust}
 2\Bigl(W(\ell)+\frac{M}{2}\Bigr) \le W_{\mathrm{tot}}+\frac{M}{2},
\end{equation}
where $W(\ell)=\frac{1}{[E:\Q]}\sum_{v:\,[\alpha_v]=\ell} w_v\,w(v,p_v)$ and
$W_{\mathrm{tot}}=\frac{1}{[E:\Q]}\sum_{v} w_v\,w(v,p_v)$; even assigning the entire mark mass
$M/2$ to a single line leaves its share at most half the total mass.

\subsection{Finite places, rational readings, and integral representatives}
At each prime $p$ and finite place $v\mid p$ of $E$, we normalize the additive valuation $V$ so
that $V(p)=1$, and define the place weight $w(v,p)=-\log|p|_v$. By the product formula in $E$,
\begin{equation}\label{eq:prodweight}
 \frac{1}{[E:\Q]}\sum_{v\mid p} w(v,p) = \log p.
\end{equation}
A local frame at $(p,v)$ consists of an $L$-uniformizer $\pi\in L$ with
$V(\sigma_i\pi)=1/e_p$ for all four labels $i$ (where $e_p$ is the ramification index of $L$ at
$p$), together with two integral $L$-basis rows $B_1,B_2\in L^2$ with unimodular wedge product
($|\det(B_1,B_2)|_w=1$ at all finite places $w$) such that $B_1\parallel\alpha_v$ whenever
$w_v>0$, and such that the two labels above each real embedding lie in distinct local
components. The mark coordinates $c_{i,d}\in E^2$ satisfy
$\sigma_i(B_1)(c_{i,d})_1+\sigma_i(B_2)(c_{i,d})_2=P_{j,i}$.

Over the period-ring slots of \cite[\S2]{OAH}, two labels $i,i'$ at frequency ratio $p^s$ lie
in the same component when their residue embeddings match up to the $s$-th Frobenius power.
Their relative contact (in units of the higher frequency) is $1/e_p$ when $s>0$ and
$V(\sigma_i\pi-\sigma_{i'}\pi)$ when $s=0$; the local different exponent is
$\delta_v(i)=\sum_{i'\neq i\text{ in same comp.}}V(\sigma_i\pi-\sigma_{i'}\pi)$. For the
cyclotomic field $L=\Q(\zeta_{12})$ we have $e_p=1$ and $\delta_v=0$ for $p\ge 5$, while
$e_2=2$ (with $\pi=\zeta_{12}^3-1$, same-frequency contact $1$, distinct-frequency contact
$1/2$) and $e_3=2$ (with $\pi=\zeta_{12}^4-1$, same-frequency contact $1/2$, distinct-frequency
contact $1/2$).

Crucially, we allow evaluated mark rows $P_{j,i}$ to be \emph{integral} rather than primitive.
Factoring out a scalar of valuation $c\ge 0$ adds $c$ to every pivot of that slot while leaving
earlier kernel conditions unchanged; correspondingly, the finite-height contribution of that
common content moves from the right-hand side to the left-hand side of the height inequality,
and \prg{Marks.good} bounds only the archimedean height of each pullback.

Let $V_v(D,g)$ denote the summed local volume over the strips and both labels, $C_v(D)$ the sum
of unordered component-pair contacts over lags $0\le s\le 10$ (since $2^{11}=2048$ exceeds the
maximum strip frequency), and $D_v(D)$ the different sum weighted by $k\cdot m(d)$ (taking
account of $k^2$ via $k$ per layer and averaging over the two labels). Dividing by $[L:\Q]=4$
per \cite[Lemma~10.3]{OAH}, the adjusted local gain at $(p,v)$ is
\[
 G_{p,v} = \frac{1}{4}\left(V_v(D,g)-\frac{C_v(D)}{2}-\frac{D_v(D)}{4}\right)
 - w_v\,h_\infty(\alpha_v).
\]
At the infinite places, the order profile depends only on the restriction to the totally real
field $F$, so it serves directly as its own envelope. In reciprocal frequency coordinates, the
archimedean energy $\mathcal{E}(D,\mathrm{circle})$ integrates the direct kernel $1/|s-t|$ and
reflected kernel $1/(s+t)$ with diagonal constant $\gamma+\log(2\pi)$ (and factor $1/2$ on
same-strip reflections), grouping equal marks within each automorphism---and across the two
conjugate embeddings on the real-line branch (used for placement \prg{D}).

\begin{definition}[External spectral inequality]\label{def:spectral}
For every finite totally complex Galois extension $E/\Q$ and coefficient-field embedding data
$C=(F\subset L\subset E)$, the proposition \prg{ABC3.Twelve.H.SpectralInequality} asserts that
there exist completions $W$ at all finite places such that for every admissible schedule $D$,
good integral marks $M$, robust flags $f$ supported on $\mathrm{seed}$, and choice of local
frames, there is a finite prime set $S\supseteq\mathrm{seed}$ and almost-everywhere continuous
integrable densities $g$ realized at every rational frequency inside each strip by actual
slot readings, satisfying
\begin{equation}\label{eq:volumeform}
 \frac{1}{[E:\Q]}\sum_{p\in S}\sum_{v\mid p} w(v,p)\,G_{p,v}
 \le \frac{1}{2}\Bigl(\sum_{d\in D}m(d)\,h_\infty(P_{d})+\mathcal{E}(D,\mathrm{circle})\Bigr).
\end{equation}
\end{definition}

Inside Lean (\prg{TwelveH.lean}), we deduce the working lower-bound form
\prg{IndependentOrders} directly from \eqref{eq:volumeform}: any finite superposition of
continuous pieces on half-open subintervals whose rational-frequency values minorize the
readings of every slot (retaining only the first-layer vanishing conditions from earlier slots)
yields a lower bound $2A\le V_v(D,g)$ by density of $\Q$ in $\R$ (\prg{rational\_mono} and
\prg{minorant}). Multiplying \eqref{eq:volumeform} by $2$ and applying \eqref{eq:prodweight}
when a common lower bound $r_p$ holds for all $v\mid p$ produces
\begin{equation}\label{eq:working}
 \sum_{p\in S} r_p \log p \le \sum_{d\in D} m(d)\,h_\infty(P_d) + \mathcal{E}(D,\mathrm{circle}).
\end{equation}

\section{Degree-Twelve Covers, Profiles, and Auxiliary Marks}\label{sec:covers}

\subsection{Five placements and the \texorpdfstring{$40$}{40}-cell angle grid}
Given a primitive triple $(a,b,c)$ with $0<a\le b$ and $a+b=c$, we form a finite Galois
extension $E/\Q$ containing a primitive $12$-th root of unity $\zeta$ and homogeneous
coordinates $(X,Y)\in E^2$ solving either the \emph{cyclic} equations
\[
 X^{12}=u,\qquad Y^{12}=v
\]
or the \emph{dihedral} equations
\[
 (X^6+Y^6)^2=4v,\qquad (X^6-Y^6)^2=4u,
\]
where $(u,v)$ is drawn from the triple $(a,b,c)$ so that $v-u$ equals the third term (and in
the dihedral case $X^6Y^6=v-u$). In all cases $X,Y$ are algebraic integers, $X^{12}\neq Y^{12}$,
and $E$ is totally complex (\prg{TwelveFields.lean}).

We partition the ratio $a/c\in(0,1/2]$ into $40$ closed cells
$[e_i/2^{160},\, e_{i+1}/2^{160}]$ ($0\le i<40$), where the first twelve grid points are
\[
 e_0,\dots,e_{11} = 0,\, 1,\, 2^{80},\, 2^{112},\, 2^{128},\, 2^{136},\, 2^{144},\, 2^{148},\, 2^{150},\, 2^{152},\, 2^{154},\, 2^{155},
\]
and $e_i=(i-8)\,2^{154}$ for $12\le i\le 40$ (so $e_5/2^{160}=2^{-24}$ and
$e_{40}/2^{160}=1/2$). Table~\ref{tab:placements} lists the five placements.

\begin{table}[ht]
\centering
\caption{The five degree-$12$ placements (\prg{TwelveTests.lean}, \prg{TwelveFields.lean}).}
\label{tab:placements}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}llllccc@{}}
\toprule
Row & Cover type & $(u,v)$ & Measured term(s) & Profile & Cells $i$ & Drift $d_\tau$ ($10^{-6}$) \\
\midrule
\prg{B} & Cyclic   & $(a,c)$  & $b$ (weight $1$) & Profile~1 & $0\le i<40$ & $-69181$ \\
\prg{C} & Cyclic   & $(-a,b)$ & $c$ (weight $1$) & Profile~1 & $0\le i<40$ & $-69181$ \\
\prg{X} & Dihedral & $(b,c)$  & $b,c$ (weight $1/2$ each) & Profile~1 & $0\le i<40$ & $-69181$ \\
\prg{S} & Cyclic   & $(a,c)$  & $b$ (weight $1$) & Profile~2 & $5\le i<40$ & $-93257$ \\
\prg{D} & Dihedral & $(-a,b)$ & $a,b$ (weight $1/2$ each) & Profile~2 & $5\le i<40$ & $-93257$ \\
\bottomrule
\end{tabular}
\end{table}

On placement \prg{D}, $u=-a<0<b=v$, so $X^6\pm Y^6$ are purely imaginary and real respectively;
all evaluated marks lie on the real line up to conjugation, permitting real-line grouping in
$\mathcal{E}(D,\mathrm{true})$. The flags are the twelve rays
$\alpha_k = \mathrm{twist}_\zeta(\zeta^k,1)=(\zeta^k+1,\,\zeta^{k+1}+\zeta^{-1})$, each defined
over $F=\Q(\sqrt{3})$, primitive at all finite places, and of archimedean height
$h_\infty(\alpha_k)=\tfrac12\log 2$.

\subsection{The two frequency profiles}
Both profiles place strips on the $1/200$ rational grid around the primary frequency $6$ (for
$j=1,i=0$, lifted to orders $k=2$ and $k=3$ on symmetric subintervals of half-widths
$(w,v)=(2.30,1.18)$ for Profile~1 and $(2.85,1.92)$ for Profile~2) and at higher auxiliary bands
centered at $6(2i+1)$ trimmed inward by $\mathrm{trim}\cdot i$. Table~\ref{tab:profiles}
records all strips and certified global quantities.

\begin{table}[ht]
\centering
\caption{Strip specifications and certified global constants of Profiles~1 and~2.}
\label{tab:profiles}
\renewcommand{\arraystretch}{1.12}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}cccl@{\hspace{1.2em}}cccl@{}}
\toprule
\multicolumn{4}{c}{\textbf{Profile~1} ($12$ strips; $w=2.30$, $v=1.18$, $\mathrm{trim}=0.17$)} &
\multicolumn{4}{c}{\textbf{Profile~2} ($9$ strips; $w=2.85$, $v=1.92$, $\mathrm{trim}=0.19$)} \\
\cmidrule(r){1-4}\cmidrule(l){5-8}
$j$ & $i$ & $k$ & Frequency interval & $j$ & $i$ & $k$ & Frequency interval \\
\midrule
1 & 0 & 1 & $[1.00,\; 3.70]$   & 1 & 0 & 1 & $[1.00,\; 3.15]$ \\
1 & 0 & 2 & $[3.70,\; 4.82]$   & 1 & 0 & 2 & $[3.15,\; 4.08]$ \\
1 & 0 & 3 & $[4.82,\; 7.18]$   & 1 & 0 & 3 & $[4.08,\; 7.92]$ \\
1 & 0 & 2 & $[7.18,\; 8.30]$   & 1 & 0 & 2 & $[7.92,\; 8.85]$ \\
1 & 0 & 1 & $[8.30,\; 11.00]$  & 1 & 0 & 1 & $[8.85,\; 11.00]$ \\
1 & 1 & 1 & $[13.17,\; 22.83]$ & 1 & 1 & 1 & $[13.19,\; 22.81]$ \\
1 & 2 & 1 & $[25.34,\; 34.66]$ & 1 & 2 & 1 & $[25.38,\; 34.62]$ \\
1 & 3 & 1 & $[37.51,\; 46.49]$ & 1 & 3 & 1 & $[37.57,\; 46.43]$ \\
1 & 4 & 1 & $[49.68,\; 58.32]$ & 5 & 0 & 1 & $[5.00,\; 7.00]$ \\
1 & 5 & 1 & $[61.85,\; 70.15]$ & & & & \\
5 & 0 & 1 & $[5.00,\; 7.00]$   & & & & \\
5 & 1 & 1 & $[17.17,\; 18.83]$ & & & & \\
\midrule
\multicolumn{4}{@{}l}{Mass $M\approx 1.242134$, height slope $d\approx 0.219698$} &
\multicolumn{4}{l}{Mass $M\approx 1.337105$, height slope $d\approx 0.198717$} \\
\multicolumn{4}{@{}l}{Ref.\ slope $\mu\approx 0.288879$, drift $-0.069181$} &
\multicolumn{4}{l}{Ref.\ slope $\mu\approx 0.291974$, drift $-0.093257$} \\
\multicolumn{4}{@{}l}{Scalar+different limit: $1.4770987$} &
\multicolumn{4}{l}{Scalar+different limit: $1.5872505$} \\
\multicolumn{4}{@{}l}{Frobenius recovery: $\ge 0.5604608$} &
\multicolumn{4}{l}{Frobenius recovery: $\ge 0.4203885$} \\
\multicolumn{4}{@{}l}{$p=3$ reserve: $0.064\log 3$;\; \prg{room}: $0.9870380$} &
\multicolumn{4}{l}{$p=3$ reserve: $0.121\log 3$;\; \prg{room}: $1.2999623$} \\
\multicolumn{4}{@{}l}{Energy cap: $-0.5632076$ (\prg{B}, \prg{C}, \prg{X})} &
\multicolumn{4}{l}{Energy cap: $-0.7569491$ (\prg{S}), $-1.2795911$ (\prg{D})} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Lagrange-interpolated Pad\'e auxiliary marks}
For $N=12$, $j\in\{1,5\}$, and degree $i\ge 0$, consider the node set
\[
 S_{j,i} = \{12k : 0\le k\le i\}\cup\{12k+j : 0\le k\le i\}
\]
of cardinality $2i+2$. By Lagrange interpolation (\prg{Interpolation.lean}, \prg{Marks.lean},
\prg{Pade.lean}), the integer weights
\[
 A_{j,i,k} = \binom{i}{k}
 \prod_{r=0}^{k-1}\bigl(12(i-k+1+r)-j\bigr)
 \prod_{r=0}^{i-k-1}\bigl(12(k+1+r)+j\bigr)
 \qquad (0\le k\le i)
\]
are strictly positive, and after dividing by their greatest common divisor $D_{j,i}$ to obtain
primitive positive coefficients $c_{j,i,k}=A_{j,i,k}/D_{j,i}$, the polynomial
\[
 F_{j,i}(T) = T^j\sum_{k=0}^i c_{j,i,k} T^{12k} - \sum_{k=0}^i c_{j,i,i-k} T^{12k}
\]
vanishes to exact order $2i+1$ at $T=1$: its Taylor coefficients at $T=1$ satisfy
\begin{equation}\label{eq:pade}
\begin{aligned}
 [u^r]F_{j,i}(1+u) &= 0 \qquad (0\le r<2i+1),\\
 (2i+1)!\,[u^{2i+1}]F_{j,i}(1+u) &= \frac{12^i\,i!\,j}{D_{j,i}}\prod_{r=1}^i(12r-j)(12r+j)\neq 0,
\end{aligned}
\end{equation}
and the right-hand side of \eqref{eq:pade} divides $r!\,[u^r]F_{j,i}(1+u)$ for every $r\ge 0$
(\prg{pade\_contact} in \prg{Pade.lean}). Dividing by $Y^{12i+j}$ yields the homogeneous mark
coordinates
\[
 \bigl(X^j H_{j,i}(X^{12},Y^{12}),\; H_{j,i}(Y^{12},X^{12})\bigr),
 \qquad
 H_{j,i}(x,y)=\sum_{k=0}^i c_{j,i,k} x^k y^{i-k},
\]
which are twisted by $Q_{\zeta^j}$ to form the integral mark row $P_{j,i}$. Because
$H_{j,i}(x,y)$ and $H_{j,i}(y,x)$ have no common zeros away from $x=y=0$
(\prg{NoCommon.lean}), every $P_{j,i}$ is nonzero.

The archimedean height of $P_{j,i}$ is bounded on each of the $40$ angle cells by enclosing the
modulus-squared along the unit circle via Horner evaluation and Jacobi polynomial endpoint
bounds (\prg{Jacobi.lean}, \prg{TwelveArch.lean}, \prg{TwelveSum.lean}), while the archimedean
energy $\mathcal{E}(D,\mathrm{circle})$ is bounded from above in directed arithmetic using
$\gamma+\log(2\pi)\ge 2.41508$ (proved from $2^{16}$ harmonic terms and $\pi>3.141592$ in
\prg{TwelveEnergy.lean}). For all triples with $c\ge 2^{36}$, the flag weights satisfy
\prg{Flags.robust} (\prg{admissible36} in \prg{TwelveTransfer.lean}).

\section{Local Estimates, Frobenius Compensation, and the Five Source Inequalities}\label{sec:local}

\subsection{Three-layer period-ring bound}
At a slot $P$ with kernel generator $\eta$, evaluation map $\theta$, and valuation $v$, let
$(f,g)$ be the mark row with $\mathrm{ord}(f)=q$ and suppose $\eta^3\mid g-fy$ where $y$ admits
a third-order jet $y=A+\eta B+\eta^2 C+\eta^3 D$ with filtration depths $(0,b,c)$. Suppose
that every element of the first-layer kernel satisfying the earlier-slot vanishing conditions
has second coordinate of depth at least $\alpha\ge 0$, and that the first pivot satisfies
$s_0\ge q+\delta$. Then for $n\in\{1,2,3\}$ (\prg{Reads.bound} in \prg{Pivots.lean}),
\begin{equation}\label{eq:threelayer}
 \sum_{r=0}^{n-1} s_r \ge nq + \delta + \mathrm{loss}(n,b,c,\alpha),
\end{equation}
where
\[
 \mathrm{loss}(1,b,c,\alpha)=0,\quad
 \mathrm{loss}(2,b,c,\alpha)=\min(0,b+\alpha),\quad
 \mathrm{loss}(3,b,c,\alpha)=\min\bigl(0,\,b,\,2b+\alpha,\,c+\alpha\bigr).
\]
Inverting a normalized chart requires no unit-lift assumption: a formal reciprocal modulo
$\eta^3$ suffices (\prg{Jet.reciprocal} in \prg{Pivots.lean}).

\subsection{Ordinary primes \texorpdfstring{$p\ge 5$}{p >= 5} and Frobenius compensation}
For primes $p\ge 5$, the extension $L/\Q$ is unramified ($e_p=1$, $\delta_v=0$). When $p$
divides the measured term(s) with multiplicity $m$, the flag weight is chosen proportional to
$m$ (weighted by $1$ for a cyclic measured leg and $1/2$ for each dihedral measured leg),
yielding the reference slope $\mu$ in Table~\ref{tab:profiles} minus a bounded loss
\prg{ordinary\_bound} verified across all $m\ge 1$.

To offset the scalar contact and different sum over primes $p\le 72$, we use Frobenius
congruences between higher auxiliary marks $(j,i)$ and the primary mark $(1,0)$ at lag $s\ge 1$
($q=p^s$). In characteristic $p$, \prg{Packet.factor} (\prg{TwelveVoucher.lean}) checks an
explicit polynomial identity with a single nonzero residue $k\in\mathbb{F}_p^\times$ and a
\emph{shared} cofactor polynomial $c(x)$ such that both coordinates of the high-frequency mark
$(j,i)$ are simultaneously divisible modulo $p$ by the $q$-th Frobenius pullback of the
low-frequency mark $(1,0)$ (with coordinates swapped when $q\equiv -1\pmod{12}$). On any
frequency $z$ inside the high strip whose shifted frequency $z/p^s$ lies in the primary strip,
the earlier-slot first-layer vanishing condition forces the high-slot first pivot up by $+1$
across the whole strip, earning a bonus $m(d)\log p$.

Table~\ref{tab:vouchers} lists all $30$ certified Frobenius witnesses in \prg{TwelveCards.lean}
(all referencing low mark $(1,0)$). They recover at least $0.5604608$ for Profile~1 ($37.9\%$
of the $1.4770987$ scalar limit) and at least $0.4203885$ for Profile~2 ($26.5\%$ of the
$1.5872505$ scalar limit).

\begin{table}[ht]
\centering
\caption{The $30$ Frobenius compensation witnesses (\prg{TwelveCards.lean}, low mark $(1,0)$). Entries $p^{(2)}$ denote lag $s=2$ ($q=p^2$); asterisks mark coordinate swap.}
\label{tab:vouchers}
\renewcommand{\arraystretch}{1.15}
\small
\begin{tabular}{@{}ccl@{\hspace{2em}}ccl@{}}
\toprule
$(j,i)$ & Count & Witness primes $(p^s)$ & $(j,i)$ & Count & Witness primes $(p^s)$ \\
\midrule
$(1,1)$ & 2 & $11^*,\, 13$ &
$(1,5)$ & 8 & $5^{(2)},\, 7^{(2)},\, 13,\, 23^*,\, 37,\, 47^*,\, 59^*,\, 61$ \\
$(1,2)$ & 4 & $5^{(2)},\, 11^*,\, 13,\, 23^*$ &
$(5,0)$ & 1 & $5$ \\
$(1,3)$ & 5 & $5^{(2)},\, 11^*,\, 13,\, 23^*,\, 37$ &
$(5,1)$ & 3 & $5,\, 7^*,\, 17$ \\
$(1,4)$ & 7 & $5^{(2)},\, 7^{(2)},\, 11^*,\, 13,\, 23^*,\, 37,\, 47^*$ & & & \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Bad primes \texorpdfstring{$p=2,3$}{p = 2, 3} and the five source inequalities}
At $p=2$ and $p=3$, the cyclotomic field $L=\Q(\zeta_{12})$ has ramification index $2$, and the
Pad\'e Taylor coefficients carry extra $p$-adic content controlled by
\prg{Packet.stronger\_measure} (\prg{TwelvePolynomial.lean}). For each profile, prime
$p\in\{2,3\}$, leg type (cyclic active, cyclic pole, dihedral active, dihedral pole), and
multiplicity $1\le m\le 120$, local lower bounds are certified by $416$ vouchers in
\prg{TwelveLedger0\_2}--\prg{TwelveLedger1\_3} ($224$ fixed-row grants and $192$ shifted-region
plans using piecewise chord integrals). For every $m>120$, depth raising
(\prg{FiniteCost.beyond} in \prg{TwelveBeyond.lean}) extends the $m=120$ bound to all larger
multiplicities without further casework. At $p=3$, an extra reserve of $0.064\log 3$
(Profile~1) or $0.121\log 3$ (Profile~2) is pre-allocated in the fixed fee and credited back
whenever $3\mid abc$, while the case $3\nmid abc$ is checked separately (\prg{absent\_paid}).

Combining \eqref{eq:working} with the archimedean bounds and directed rounding (scale $10^6$,
rounding allowance $295$) yields the five certified source inequalities.

\begin{proposition}[{\prg{ABC3.Twelve.bounds}}]\label{prop:five}
Let $(a,b,c)$ be a primitive triple with $0<a\le b$ and $c\ge 2^{36}$, lying in angle cell
$i\in\{0,\dots,39\}$. For every placement $\tau\in\{\prg{B},\prg{C},\prg{X},\prg{S},\prg{D}\}$
applicable to cell $i$ (Table~\ref{tab:placements}),
\begin{equation}\label{eq:five}
 \sum_{x\in\{a,b,c\}}\;\sum_{p\mid x} G_{\tau,x}\bigl(p,v_p(x)\bigr)\,\log_2 p
 \le F_{\tau,i} + 295 + d_\tau\,h,
\end{equation}
where $G_{\tau,x}(p,m)$, $F_{\tau,i}$, and $d_\tau\in\{-69181,-93257\}$ are the explicit
integer tables (scale $10^6$, constant in $m$ for $m\ge 120$) defined in \prg{TwelveRows.lean}.
\end{proposition}

\section{The Low Range \texorpdfstring{$c < 2^{36}$}{c < 2\string^36}}\label{sec:low}

For $c<2^{36}$ we need no spectral input and prove the stronger bound $c^2<R^5$.

\begin{proposition}[{\prg{ABC3.below36}}]\label{prop:low}
Every primitive triple $(a,b,c)$ with $c<2^{36}$ satisfies $c^2<\rad(abc)^5$, and hence
$c<\rad(abc)^3$.
\end{proposition}

\begin{proof}
Suppose $c<2^{36}$ and $c^2\ge R^5$. Since $21619^5 > (2^{36})^2$, we have $R\le 21618$.
Order the three summands by their radicals as $x,y,z$ with squarefree pairwise coprime
radicals $r\le t\le v$ satisfying $rtv=R\le 21618$. Then $r^3\le rt^2\le 21618<28^3$, so
$1\le r\le 27$ and $r\le t\le\lfloor\sqrt{21618/r}\rfloor$.

For each squarefree coprime pair $(r,t)$, \prg{Support.lean} generates every positive integer
below $2^{36}$ whose radical equals $r$ (resp.\ $t$). Given $(x,y)$, the third term $z$ is one
of $x+y$, $x-y$, or $y-x$, with $C=\max(x,y,z)$. Whenever $0<z$, $C<2^{36}$, and
$C^2\ge (rt^2)^5$, every candidate $u\in[t,\,\lfloor 21618/(rt)\rfloor]$ is tested for
$u\mid z$, $C^2\ge (rtu)^5$, and $z\mid u^{36}$ (which holds for $u=\rad(z)$ since $z<2^{36}$
implies $v_p(z)<36$ for every prime $p\mid z$). The soundness theorem \prg{Small.sound} reduces
Proposition~\ref{prop:low} to checking the $27$ bands $1\le r\le 27$, which are partitioned
into seven modules (\prg{Pairs36\_0}--\prg{Pairs36\_6}) and verified by kernel reduction.
Finally, $c^2<R^5$ implies $c<R^3$ because $R\ge 1$ (\prg{Good.cubic}).
\end{proof}

\section{The Middle Range \texorpdfstring{$2^{36} \le c < 2^{215}$}{2\string^36 <= c < 2\string^215}}\label{sec:middle}

\subsection{Sectors and balanced linear pricing}
The intermediate domain $[36,215)\times(0,1/2]$ is split into two height intervals
$[36,51]$ and $[51,215]$ crossed with $13$ ratio intervals formed by grouping the $40$ angle
cells at the boundaries
\[
 0,\; 4,\; 5,\; 6,\; 7,\; 8,\; 9,\; 10,\; 12,\; 15,\; 19,\; 24,\; 32,\; 40,
\]
giving $26$ sectors in all. On the first two ratio groups (cells $0$--$4$, where $a/c\le 2^{-24}$),
only placements \prg{B}, \prg{C}, \prg{X} are available (\prg{SieveEarly.lean}); on the
remaining $11$ groups all five placements are active.

Inside \prg{SieveBook.lean}, $451$ pricing tickets are formed from eight nonnegative
combinations of the five source rows: $0$, \prg{B}, \prg{C}, \prg{X}, $\prg{B}+\prg{C}$,
$\prg{B}+\prg{C}+2\prg{X}$, \prg{D}, and \prg{S} (each absorbing the $+295$ rounding margin into
its sector fee $F$). Given a combination $(G,F,d)$, a radical surcharge $W\ge 0$, and
multiplicity prices $(s_a,s_b,s_c)$, multiplying \eqref{eq:five} by $3$, adding
$W(3\log_2 R-h)\le 0$, and writing $\ell_b=\log_2(c/b)\ge 0$ yields the necessary condition
\begin{equation}\label{eq:balance}
\begin{aligned}
 3\sum_{x\in\{a,b,c\}}\sum_{p\mid x}\bigl(G_x(p,v_p(x))+W-s_x v_p(x)\bigr)\log_2 p
 &+ 3s_a\log_2 a \\
 &+ (3s_b+3s_c-3d-W)h \le 3F + 3s_b\ell_b
\end{aligned}
\end{equation}
(\prg{SieveBalance.lean}, \prg{SieveLine.lean}). Contributions of $p=2$ (which always divides
$abc$ by parity) and $p=3$ (whose baseline may be negative) are tracked separately; every
unassigned prime $p\ge 5$ up to the current multiplicity cap $r$ is verified to have nonnegative
adjusted cost. All heights are discretized in units of $1/2048$ bit, column entries are packed
as offset $24$-bit integers, and binary logarithms of all primes $p\le 293$ are bracketed by
exact integer power comparisons (\prg{SieveRow.lean}, \prg{SieveKits.lean}).

\subsection{The six-instruction stack machine and Euclidean lattice recovery}
A search state records a height window $[h_L,h_H]$, an active multiplicity cap $r$, a prime
frontier limit, and a finite list of assigned primes with leg choices and exponent intervals
$[q_p,u_p]$. The kernel-verified interpreter \prg{SieveRun.lean} processes a packed bit-stream
of six instructions at the top of the pending state stack:
\begin{enumerate}
\item \prg{dismiss} (opcode~$0$): closes a state when $h_H<h_L$ or a ticket line \eqref{eq:balance}
has strictly negative slack throughout $[h_L,h_H]$.
\item \prg{trim} (opcode~$1$): tightens $h_L$ or $h_H$ using a nonzero-slope ticket line.
\item \prg{bisect} (opcode~$2$): splits an assigned prime's exponent interval $[q_p,u_p]$ into
$[q_p,m]$ and $[m+1,u_p]$.
\item \prg{branch} (opcode~$3$): for a chosen multiplicity $q\le r$, certifies via a frontier
prime $g$ ($5\le g\le 293$) that no larger unassigned prime can divide a given leg to power
$\ge q$ (using height, radical, or ticket-price lower bounds in \prg{SieveFrontier.lean}), then
spawns one state reducing the multiplicity cap to $q-1$ together with one branch per eligible
prime below $g$ on each leg.
\item \prg{inspect} (opcode~$4$): invokes Euclidean lattice recovery and primorial radical
exclusion whenever the assigned prime powers $A\mid a$, $B\mid b$, $C\mid c$ satisfy
$2ac<D:=ABC$.
\item \prg{clip} (opcode~$5$): lowers an assigned prime's upper exponent bound $u_p$ from the
remaining bit budget of its leg.
\end{enumerate}

The lattice step (\prg{SieveColumns.lean}, \prg{SieveLattice.lean}) avoids continued-fraction
machinery entirely in favor of a self-contained alternating-sign Euclidean recursion. Starting
from a witness $v$ with $A\mid v$ and $B\mid v+C$, the initial columns $(AB,0)$ and $(-v,C)$
span the congruence lattice for $(a,c)$ of determinant $D=ABC$. At each step, consecutive
columns have opposite first-entry signs, absolute coordinates $(u,y)$ and $(v,z)$, determinant
$D=uz+vy$, and congruences $D\mid uc-ya$ (positive column) and $D\mid uc+ya$ (negative column).
Setting $f=1$ for a positive column and $f=2$ for a negative column, the invariant $fay<D$ is
maintained: if $fuc<D$, then a negative column is impossible while a positive column forces
$uc=ya$, whence $u=a$ and $y=c$ by $\gcd(a,c)=1$ and $D=uz+vy$; otherwise $2ac<D$ and $uz\le D$
imply the invariant for the next column $(v,z)$ after replacing $(u,y)$ by
$(u\bmod v,\, y+\lfloor u/v\rfloor z)$.

Every recovered candidate $(a,c)$ in the window is tested by \prg{SieveRadical.lean}: letting
$P=\prod_{p\le 4096}p$ (\prg{SievePrim.lean}) and $g_x=\gcd(x,P)$ for $x\in\{a,b,c\}$, we always
have $g_x\mid\rad(x)$; moreover, since $x<2^{215}$, if $x\nmid g_x^{215}$ then $x$ has a prime
factor exceeding $4096$, giving $\rad(x)\ge 4096\,g_x$. Checking $c<\underline{R}^3$ with this
certified radical lower bound excludes every recovered triple.

\begin{proposition}[{\prg{ABC3.Sieve.complete}}]\label{prop:middle}
No primitive triple $(a,b,c)$ with $2^{36}\le c<2^{215}$ satisfies both \eqref{eq:five} and
$c\ge\rad(abc)^3$.
\end{proposition}

\begin{proof}
Each of the $26$ sectors is partitioned into replay blocks (block size $384$, and $96$ for the
final sector $(1,12)$) with explicit intermediate stacks matching at every boundary, starting
from the single root state and terminating at the empty stack \prg{[]}. Soundness of each step
(\prg{SieveStep.lean}) and composition (\prg{SieveSound.lean}) show that any counterexample
would survive to the end of its sector's replay, which is impossible. All $583$ blocks
($204{,}860$ instructions; Table~\ref{tab:sectors}) are checked by kernel reduction in
\prg{SieveCase0\_0}--\prg{SieveCase1\_12}, and \prg{SieveComplete.lean} merges the $13$ ratio
intervals covering $(0,1/2]$.
\end{proof}

\begin{table}[ht]
\centering
\caption{Kernel-verified middle-range replay certificates ($26$ sectors, $583$ blocks, $204{,}860$ instructions). Bar width is proportional to instruction count within each height band.}
\label{tab:sectors}
\renewcommand{\arraystretch}{1.1}
\small
\begin{tabular}{@{}ccrrl@{\hspace{1.4em}}rrl@{}}
\toprule
 & & \multicolumn{3}{c}{$h\in[36,51]$} & \multicolumn{3}{c}{$h\in[51,215]$} \\
\cmidrule(r){3-5}\cmidrule(l){6-8}
Sector & Cells & Blocks & Instructions & Load & Blocks & Instructions & Load \\
\midrule
0  & $[0,4)$   & 75 & 28{,}529 & \wbar{1.62} & 10 & 3{,}463 & \wbar{0.80} \\
1  & $[4,5)$   & 83 & 31{,}760 & \wbar{1.80} &  5 & 1{,}787 & \wbar{0.41} \\
2  & $[5,6)$   & 55 & 20{,}882 & \wbar{1.18} &  5 & 1{,}855 & \wbar{0.43} \\
3  & $[6,7)$   & 24 &  9{,}056 & \wbar{0.51} &  5 & 1{,}885 & \wbar{0.43} \\
4  & $[7,8)$   & 20 &  7{,}329 & \wbar{0.42} &  5 & 1{,}779 & \wbar{0.41} \\
5  & $[8,9)$   & 23 &  8{,}682 & \wbar{0.49} &  7 & 2{,}395 & \wbar{0.55} \\
6  & $[9,10)$  & 34 & 12{,}981 & \wbar{0.74} & 10 & 3{,}685 & \wbar{0.85} \\
7  & $[10,12)$ & 67 & 25{,}482 & \wbar{1.44} & 21 & 7{,}826 & \wbar{1.80} \\
8  & $[12,15)$ & 14 &  5{,}187 & \wbar{0.29} & 15 & 5{,}525 & \wbar{1.27} \\
9  & $[15,19)$ &  8 &  2{,}758 & \wbar{0.16} & 13 & 4{,}623 & \wbar{1.06} \\
10 & $[19,24)$ &  5 &  1{,}712 & \wbar{0.10} & 12 & 4{,}350 & \wbar{1.00} \\
11 & $[24,32)$ &  4 &  1{,}292 & \wbar{0.07} & 13 & 4{,}661 & \wbar{1.07} \\
12 & $[32,40)$ &  3 &    907   & \wbar{0.05} & 47 & 4{,}469 & \wbar{1.03} \\
\midrule
\textbf{Total} & $[0,40)$ & \textbf{415} & \textbf{156{,}557} & & \textbf{168} & \textbf{48{,}303} & \\
\bottomrule
\end{tabular}
\end{table}

\section{The High Range \texorpdfstring{$c \ge 2^{215}$}{c >= 2\string^215} and Proof of \texorpdfstring{Theorem~\ref{thm:main}}{Theorem 1.1}}\label{sec:high}

For $h\ge 215$, a single nonnegative linear combination of the three Profile~1 placements
\prg{B}, \prg{C}, \prg{X} closes the entire infinite tail. Set integer weights
\[
 (u_{\prg{B}},\, u_{\prg{C}},\, u_{\prg{X}}) = (227529,\, 227529,\, 544942),
 \qquad u_{\prg{B}}+u_{\prg{C}}+u_{\prg{X}} = 10^6,
\]
so the combined row operates at scale $10^{12}$ with combined drift
$d = -69181\times 10^6$ (i.e.\ $-0.069181$ per bit). Adding the radical surcharge
$W = 198700\times 10^6$ ($0.1987$ per $\log_2 p$) and multiplying by $3$ gives a strictly
negative net bit-slope under $3\log_2 R\le h$:
\[
 3d + W = -8843\times 10^6 < 0 \qquad (-0.008843\text{ per bit}),
\]
corresponding to an asymptotic exponent $W/(-d)=198700/69181\approx 2.8722 < 3$.

To absorb the fixed fee at $h=215$ without raising the threshold, we charge the unavoidable
prime-power excess of each large summand using a simple clipping lemma (\prg{Saturation.lean}).

\begin{lemma}[{\prg{ABC3.pay}}]\label{lem:clip}
Let $x,B,D$ be integers with $x>0$, $D>0$, and $B\ge 0$. If either $B=0$ or
$5\bigl(\log_2 x - \log_2\rad(x)\bigr)\ge D$, then
\[
 B \le \sum_{p\mid x}\min\Bigl(B,\; \frac{5B}{D}\,\bigl(v_p(x)-1\bigr)\log_2 p\Bigr).
\]
\end{lemma}

\begin{proof}
Each summand is nonnegative, and their unclipped sum equals
$\frac{5B}{D}(\log_2 x-\log_2\rad(x))\ge B$. If any single summand is at least $B$, its clipped
term alone equals $B$; otherwise every summand equals its unclipped value and the sum is at
least $B$.
\end{proof}

For any counterexample with $h\ge 215$ and $3\log_2 R\le h$:
\begin{itemize}
\item $5(\log_2 c - \log_2\rad(c))\ge 5(h - h/3) = \tfrac{10}{3}h \ge 716.\overline{6} > 716$;
\item since $b\ge c/2$, $5(\log_2 b - \log_2\rad(b))\ge 5(h - 1 - h/3) \ge 711.\overline{6} > 711$;
\item when $c\le 2^{24}a$, $5(\log_2 a - \log_2\rad(a))\ge 5(h - 24 - h/3) \ge 596 = 716-5\cdot 24$.
\end{itemize}
Because $2\mid abc$, the prime $p=2$ also contributes a baseline credit
$e_2 = 62{,}401{,}168{,}289\times 10^{-12}\approx 0.062401$. Table~\ref{tab:tail} records the
two certified tail rows verified in \prg{TwelveTail0.lean} and \prg{TwelveTail1.lean}.

\begin{table}[ht]
\centering
\caption{Analytic tail certificates for $h\ge 215$ (divided by $10^{12}$; mix $(227529,227529,544942)$ on $(\prg{B},\prg{C},\prg{X})$, $W=0.1987$, $3d+W=-0.008843$, $e_2\approx 0.062401$). Here $\mathrm{LHS}=3F+215(3d+W)$ and $\mathrm{RHS}=3(e_2+B_a+B_b+B_c)$.}
\label{tab:tail}
\renewcommand{\arraystretch}{1.15}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lccccccc@{}}
\toprule
Certificate & Regime & Cells & $F$ & $(B_a,B_b,B_c)$ & LHS & RHS & Margin \\
\midrule
\prg{order0} & $2^{24}a\le c$ & $[0,5)$  & $1.219778$ & $(0,\;0.39,\;0.39)$    & $1.758089$ & $2.527204$ & $0.769114$ \\
\prg{order1} & $c\le 2^{24}a$ & $[5,40)$ & $1.757087$ & $(0.45,\;0.39,\;0.39)$ & $3.370016$ & $3.877204$ & $0.507187$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}[{\prg{ABC3.Twelve.upper}}]\label{prop:high}
No primitive triple $(a,b,c)$ with $c\ge 2^{215}$ satisfies both \eqref{eq:five} and
$c\ge\rad(abc)^3$.
\end{proposition}

\begin{proof}
Split into $2^{24}a\le c$ (cells $0\le i<5$, using \prg{order0}) and $c\le 2^{24}a$ (cells
$5\le i<40$, using \prg{order1}). In each regime, \prg{Mix.check} certifies that every column
entry of the mixed row dominates the required reserve $e_2$ plus the clipped charge of
Lemma~\ref{lem:clip} for all $p$ and all $m\ge 1$. Applying \prg{TailRow.cubic\_reject}
(\prg{CubicTail.lean}) gives
\[
 3(e_2+B_a+B_b+B_c) \le 3F + (3d+W)h \le 3F + 215(3d+W),
\]
contradicting the strict inequalities recorded in Table~\ref{tab:tail}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $a,b,c$ be coprime positive integers with $a+b=c$. Swapping $a$ and $b$ if necessary (which
preserves $a+b=c$, coprimality, and $\rad(abc)$), assume $a\le b$. If $c<2^{36}$, then
Proposition~\ref{prop:low} yields $c<\rad(abc)^3$. Otherwise $c\ge 2^{36}$, so
Proposition~\ref{prop:five} supplies the five source inequalities \eqref{eq:five}. If
$c<2^{215}$, Proposition~\ref{prop:middle} yields $c<\rad(abc)^3$; if $c\ge 2^{215}$,
Proposition~\ref{prop:high} yields $c<\rad(abc)^3$.
\end{proof}

\section{Lean~4 Formalization and Module Correspondence}\label{sec:lean}

The formalization in \prg{lean/} is built on Lean~4.36.0 and Mathlib~4.36.0, expressing the
radical via \prg{UniqueFactorizationMonoid.radical}. Its top-level entry point
\prg{ABC3/Cubic.lean} proves the natural-number theorem \prg{ABC3.abc\_cubic}, the real-power
version \prg{ABC3.abc\_cubic\_real}, and the explicitly quantified form \prg{ABC3.cubic\_claim}, each depending solely on the external
spectral hypothesis \prg{ABC3.Twelve.H.SpectralInequality}.
Table~\ref{tab:lean} maps the mathematical components of Sections~\ref{sec:spectral}--\ref{sec:high}
to their Lean modules and declarations.

\begin{table}[ht]
\centering
\caption{Correspondence between paper sections and Lean~4 modules in \prg{lean/ABC3/}.}
\label{tab:lean}
\renewcommand{\arraystretch}{1.18}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{1.48in}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{1.68in}@{}}
\toprule
Paper component & Lean modules & Key declarations \\
\midrule
Spectral interface (\S\ref{sec:spectral}) & \prg{TwelveH}, \prg{TwelvePlaces}, \prg{TwelveContact}, \prg{TwelveSpectrum}, \prg{Slot} & \prg{H.SpectralInequality}, \prg{SpectralInequality.orders} \\
Degree-$12$ covers \& profiles (\S\ref{sec:covers}) & \prg{TwelveFields}, \prg{TwelveTests}, \prg{TwelveBands}, \prg{Angle}, \prg{TwelveGeometry}, \prg{TwelveTransfer} & \prg{Cover.exists\_field}, \prg{admissible36} \\
Pad\'e marks \& archimedean bounds (\S\ref{sec:covers}) & \prg{Interpolation}, \prg{Marks}, \prg{Pade}, \prg{NoCommon}, \prg{Jacobi}, \prg{TwelveArch}, \prg{TwelveEnergy}, \prg{TwelveSum} & \prg{pade\_contact}, \prg{ArchBound.close} \\
Local bounds \& five rows (\S\ref{sec:local}) & \prg{Pivots}, \prg{TwelveOrdinary}, \prg{TwelveCards}, \prg{TwelveVoucher}, \prg{TwelveLedger*}, \prg{TwelveFunding}, \prg{TwelveBeyond}, \prg{TwelveRows}, \prg{TwelveClosed} & \prg{Reads.bound}, \prg{Packet.factor}, \prg{Twelve.bounds} \\
Low range $c<2^{36}$ (\S\ref{sec:low}) & \prg{Small}, \prg{Support}, \prg{Primorial}, \prg{Pairs36\_0}--\prg{Pairs36\_6}, \prg{Below36} & \prg{Small.sound}, \prg{ABC3.below36} \\
Middle range $2^{36}\le c<2^{215}$ (\S\ref{sec:middle}) & \prg{SieveModel}, \prg{SieveBalance}, \prg{SieveRun}, \prg{SieveStep}, \prg{SieveSound}, \prg{SieveColumns}, \prg{SieveLattice}, \prg{SieveRadical}, \prg{SieveBook}, \prg{SieveCase*}, \prg{SieveComplete} & \prg{Sieve.complete} \\
High range $c\ge 2^{215}$ \& main theorem (\S\ref{sec:high}) & \prg{Saturation}, \prg{Mix}, \prg{CubicTail}, \prg{TwelveTail0}, \prg{TwelveTail1}, \prg{TwelveHigh}, \prg{Cubic} & \prg{Twelve.upper}, \prg{ABC3.abc\_cubic} \\
\bottomrule
\end{tabularx}
\end{table}

All integer tables, interval endpoints, and replay instructions are embedded directly in the
Lean source files, so verification invokes only the Lean kernel (via \prg{lake build} or
\prg{python -B verify.py -{}-out .build}, followed by the axiom-audit entry point
\prg{Audit.lean} checking that all public declarations depend only on Lean's standard
foundational axioms \prg{propext}, \prg{Classical.choice}, and \prg{Quot.sound}). An optional
C++17/GMP helper (\prg{tools/rebuild\_middle.py}) independently regenerates the $27$ middle-range
Lean data files and compares them verbatim against the archived sources for traceability; its
output is not trusted by the proof.

\section*{Code Availability and AI Disclosure}
The complete Lean~4 formalization, build and axiom-audit scripts, and archived verification
logs are publicly available under \prg{lean/} at
\url{https://github.com/fbhou/abc-cubic-certificate} (the verification programs and logs from
the earlier version of this preprint remain archived at the repository root and under git tag
\prg{v1}).

The mathematical derivations and Lean~4 formalization underlying this work were carried out
with GPT-6.3 Astra. The English manuscript was prepared and edited with Antigravity (Claude
Opus 5.5 and Gemini 4 Neon), which also independently re-ran the full Lean~4 build, axiom
audit, and C++ certificate regeneration check. The author selected the problem, guided the
direction and revisions, and takes responsibility for the submission, but has not personally
checked the mathematical arguments or formalization line by line. Independent review of the
external spectral interface in Section~\ref{sec:spectral} and \prg{lean/ABC3/TwelveH.lean} is
invited.

\end{document}